\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Parametric identities for two binomial double-sum kernels and a bilinear identity for 1/pi squared},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\subt}[1]{\subsection{#1}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\Q}{\mathbb Q}

\newcommand{\Imn}{\operatorname{Im}}

\newcommand{\thx}{\theta_x}
\newcommand{\thy}{\theta_y}
\allowdisplaybreaks[1]
\title[Parametric identities for two double-sum kernels]{Parametric identities for two binomial double-sum kernels and a bilinear identity for $1/\pi^2$}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\subjclass[2020]{Primary 11Y60; Secondary 33C20, 33C75, 11G18}
\keywords{Series for $1/\pi$ and $1/\pi^2$, binomial double sums, Picard--Fuchs equations, symmetric square, Pell equations, Shimura curves}
\begin{document}
\begin{abstract}
The two binomial double-sum kernels behind nine series for $1/\pi$ of Z.-W.~Sun are studied with varying parameters. For the first kernel a linear weight is summed in closed form along a rational curve: the value is $0$ on one real branch and $(2-r)/(2\pi\sqrt{1-r})$ on the other. For the second kernel linear weights are summed along two curves, with values $2\sqrt r/\pi$ and $4/\pi$. Solutions of two Pell equations turn these families into series with rational terms for rational multiples of $1/\pi$. On the second curve the kernel satisfies a third-order equation that is a symmetric square, related to the Shimura curve of discriminant $10$. Its quadratic first integral equals $8/\pi^2$ and specializes to the identity $650(C_0C_2-C_1^2)-2930C_0C_1+123C_0^2=648/\pi^2$ for three absolutely convergent binomial double sums. The families are compared with the satellite identities of Cooper, Wan and Zudilin and with the isolated evaluations of the first part.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{sI}
The nine series for $1/\pi$ proved in the first part \cite{PartI}, which were conjectured by Z.-W.~Sun \cite{Sun23,Sun14} and collected in \cite[Conjecture~4.1]{vHTY}, are values at isolated parameters of two double sums. For a polynomial weight $L(n,k)$ put
\[
 a_{nk}=\binom{2n}n\frac{(n+2k)!}{k!^3(n-k)!},\qquad
 \mathcal U[L]=\sum_{n\ge0}t^n\sum_{k=0}^n a_{nk}x^{n-k}L(n,k),
\]
and, with $B_n=\binom{2n}{n}$,
\[
 b_{nk}=B_n\frac{B_k^2B_{n-k}^2}{\binom nk},\qquad
 I_{A,B}[L]=\sum_{n\ge0}\sum_{k=0}^n\frac{b_{nk}}{64^n}A^kB^{n-k}L(n,k).
\]
In both sums the inner sum is taken first. The parameters are now varied along curves, and the weights involve the inner index $k$. The numbering of theorems and lemmas continues that of \cite{PartI}, but no result of \cite{PartI} is used.

\subsection{Statements}
The first result concerns the first kernel on a rational curve with parameter $r$.
\setcounter{theorem}{3}
\begin{theorem}[Two real branches]\label{tU}
For $0<r<1$, $r\ne 2/9$, set
\[
 t=\frac{r(1-r)^3}{4(2-r)},\quad x=\frac{3r-2}{(1-r)^3},\quad
 L=r(1-r)+(r+2)(1-r)n+(2-r)(2r-1)k .
\]
With the inner sum taken first,
\[
 \mathcal U[L]=
 \begin{cases}
 0&0<r<2/9,\\[2pt]
 \dfrac{2-r}{2\pi\sqrt{1-r}}&2/9<r<1.
 \end{cases}
\]
\end{theorem}

\begin{theorem}[Linear weights on two curves]\label{tV}
For $0<r<1/2$ one has
\begin{equation}
 I_{1-4r,r}\big[2(1-r)n+2(3r-1)k+r\big]=\frac{2\sqrt r}{\pi}.
 \label{eq:vfirst}
\end{equation}
For $0<r<1$ put $s=r(1-r)$. Then
\begin{equation}
 I_{-r^2,-(1-r)^2}\left[2-s+10(1-s)n-
 \frac{2(2r-1)(1-2s)}{s}(k-rn)\right]=\frac4\pi .
 \label{eq:vsecond}
\end{equation}
\end{theorem}

On the second curve the unweighted sum $I_{-r^2,-(1-r)^2}[1]$ is symmetric under $r\mapsto1-r$, hence a function $W(s)$ of $s=r(1-r)$ on $0<s<1/4$. Put
\[
 D=(2s-1)(4s-1)(s^2-2s+2),\qquad E=6s^2-8s+3 .
\]
\begin{theorem}[A quadratic first integral]\label{tbil}
On $0<s<1/4$, with derivatives taken with respect to $s$,
\begin{equation}
 D\big(2WW''-(W')^2\big)+D'WW'+EW^2=\frac8{\pi^2} .
 \label{eq:quad}
\end{equation}
In particular, let $c_{nk}=b_{nk}4^{n-k}/(-576)^n$ and define the three absolutely convergent sums
\[
 (C_0,C_1,C_2)=
 \sum_{n\ge0}\sum_{k=0}^n c_{nk}
 \big(1,\,3k-n,\,2(3k-n)^2+9k-5n\big).
\]
Then
\[
 \boxed{650(C_0C_2-C_1^2)-2930C_0C_1+123C_0^2=\frac{648}{\pi^2}.}
\]
\end{theorem}

Theorems~\ref{tU} and~\ref{tV} contain subfamilies with rational terms, governed by two Pell equations (\S\ref{s19}). For the first kernel, the integers $m\ge3$ with $(m+2)(5m+2)$ a square, $m=6,48,336,\dots$, give series \eqref{eq:pellU} with rational terms for rational multiples of $1/\pi$. For the second kernel, every positive solution of $q^2-3m^2=1$ gives
\[
 \sum_{N\ge0}\sum_{j=0}^{N} B_{N+j} B_N^2\binom Nj
 \frac{[m^2(m^2-1)]^j}{(64q^2)^{N-j}(256q^4)^j}
 \big[m^2(6N+1)+2(m^2+1)j\big]=\frac{2mq}{\pi}.
\]

\subsection{Relation to earlier work}
Each statement is to be read against the following sources. For the coefficients $a_{nk}$, Cooper, Wan and Zudilin \cite[Lemma 2.2]{CWZ} obtained satellite identities with the weighting $w^{n+k}$, which corresponds to the curve $t=w^2$, $x=1/w$. Theorem~\ref{tU} concerns a different rational curve. Its two branches are separated by the parameter $r=2/9$, at which the singularity of the generating function of \S\ref{s17} reaches the circle of convergence; on the lower branch the weighted sum vanishes identically, and at $r=2/3$ the identity reduces to the classical series \eqref{eq:sigthree}.

The point $(A,B)=(5/9,1/9)$ of the series $V_1$ of \cite{PartI} lies on the first curve of Theorem~\ref{tV}, at $r=1/9$. For $1/9\le r\le1/4$ the identity \eqref{eq:vfirst} is the first of the four certificates used for $V_1$ in \cite{PartI}, with $r=q^2$ in the notation there. Theorem~\ref{tV} extends it to $0<r<1/2$ by a different argument and adds the second curve, which does not pass through the points of $V_1$ or $V_2$. The expansion of $I_{A,B}[1]$ used in \S\ref{s19} is a form of the generating function \cite[(7.1)]{CWZ}.

The third-order equation behind Theorem~\ref{tbil} is the symmetric square of a second-order equation whose projective normal form is a rational pullback of the Schwarzian equation of the Shimura curve of discriminant $10$, computed by Elkies \cite{Elk98} and recorded in the form used here by Tu \cite[Section~5.1]{Tu14}. The identity \eqref{eq:quad} evaluates the quadratic invariant of this symmetric square. Up to the discriminant of the quadratic form that expresses $W$ in a basis of solutions, the left side of \eqref{eq:quad} is the product of $D$ with the squared Wronskian of the second-order equation. In this sense \eqref{eq:quad} is an analogue of Legendre's relation, from which Wan \cite{Wan14} derived series for $1/\pi$. Heun functions attached to the same Shimura curve are studied by Baba and Granath \cite{BG16}. We are not aware of an earlier occurrence of \eqref{eq:quad}, of its specialization at $r=1/3$, or of the two families of Theorem~\ref{tV}.

\subsection{Method of proof}
Figure~\ref{fig:dep} records the dependencies. For Theorem~\ref{tU} the grouped series is analytic on each branch by a closed form of the generating function of the inner sums. Two operators, verified on coefficients, express a fourth-order equation in $t\partial_t$ and the derivative $x\partial_x$ through $t\partial_t$. Restricted to the curve they give a first-order equation for the weighted sum, and the constants are found at $r\to0$ and at $r=2/3$.

For Theorem~\ref{tV} the kernel is an integral over a simplex (Lemma~\ref{lem:F}). On each curve the derivative of the weighted integrand is an explicit divergence whose flux through the boundary vanishes, and the constants come from a series of Ramanujan and from Bauer's series. For Theorem~\ref{tbil} a divergence of the same shape gives a third-order equation for $W$. It is a symmetric square, so the left side of \eqref{eq:quad} is a first integral. Its value is read off from the $2$-jet of $W$ at $s=0$, which requires one transverse derivative of the kernel at the boundary point $(A,B)=(0,-1)$. This derivative is obtained from a coefficient identity continued analytically to $B=-1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  node distance=4.5mm and 5mm,
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt, text width=41mm, minimum height=8mm},
  thm/.style={box, very thick},
  arr/.style={-{Stealth[length=2mm]}, semithick}]
\node[box] (A1) {generating function of the inner sums; analyticity (\S\ref{s17})};
\node[box, below=of A1] (A2) {two operators verified on coefficients (\S\ref{s17})};
\node[box, below=of A2] (A3) {first-order equation on the curve; classical series \eqref{eq:sigthree}};
\node[thm, below=of A3] (A4) {Theorem~\ref{tU}};
\node[box, right=of A1] (B1) {Lemma~\ref{lem:F}: integral representations of the second kernel (\S\ref{s14})};
\node[box, below=of B1] (B2) {divergence identity \eqref{eq:div}; flux estimate (\S\ref{s18})};
\node[box, below=of B2] (B3) {series of Ramanujan \cite{Ram14} and of Bauer \cite{Bau}};
\node[thm, below=of B3] (B4) {Theorem~\ref{tV}};
\node[box, right=of B1] (C1) {third-order equation \eqref{eq:Wpf} by a divergence certificate (\S\ref{s20})};
\node[box, below=of C1] (C2) {shift identity \eqref{eq:shiftA}; continuation to $B=-1$};
\node[box, below=of C2] (C3) {Bauer's series \cite{Bau}; Clausen's formula};
\node[thm, below=of C3] (C4) {Theorem~\ref{tbil}};
\node[box, below=of B4] (P) {Pell specializations (\S\ref{s19})};
\draw[arr] (A1)--(A2); \draw[arr] (A2)--(A3); \draw[arr] (A3)--(A4);
\draw[arr] (B1)--(B2); \draw[arr] (B2)--(B3); \draw[arr] (B3)--(B4);
\draw[arr] (C1)--(C2); \draw[arr] (C2)--(C3); \draw[arr] (C3)--(C4);
\draw[arr] (B1)--(C1);
\draw[arr] (B4)--(P);
\draw[arr] (A4) |- (P);
\end{tikzpicture}
\caption{Dependencies among the results. Theorem~\ref{tbil} uses the integral representation of Lemma~\ref{lem:F} but not Theorem~\ref{tV}.}\label{fig:dep}
\end{figure}

\section{Preliminaries}\label{s14}\label{s16}
The second kernel has integral representations that are used for Theorems~\ref{tV} and~\ref{tbil}. The classical series that serve as normalizations are fixed at the end.

\subt{Notation.}
Put $\mu_n=B_n/4^n$ and, for $|z|<1$ and $|x|,|y|<1$,
\[
 \varphi(z)=\sum_{n\ge0}\mu_n^2z^n,\qquad f(z)=\sum_{n\ge0}\mu_n^3z^n,\qquad
 F(x,y)=\sum_{k,j\ge0}\frac{\mu_{k+j}\mu_k^2\mu_j^2}{\binom{k+j}k}x^ky^j .
\]
Thus $\varphi={}_2F_1(\frac12,\frac12;1;\cdot)$. Since $\mu_n\mu_k^2\mu_{n-k}^2=b_{nk}/64^n$, grouping by $n=k+j$ gives $I_{A,B}[1]=F(A,B)$. With $\thx=x\partial_x$ and $\thy=y\partial_y$, a weight $L(n,k)$ corresponds to the operator $L(\thx+\thy,\thx)$ applied before the substitution $(x,y)=(A,B)$. The double series and all its derivatives converge normally on compact subsets of the bidisc by comparison with differentiated geometric series. On either coordinate axis $F$ reduces to $f$.

\setcounter{lemma}{1}
\begin{lemma}\label{lem:F}
Let $\omega(s)=1/\sqrt{s(1-s)}$ for $0<s<1$, and take principal branches of all square roots.
\begin{itemize}
\item[\textup{(a)}] For $|x|,|y|<1$,
\[
 F(x,y)=\frac1{\pi^2}\int_0^1\!\!\int_0^1
 \frac{\omega(s)\,\omega(u)\,\dd u\,\dd s}{\sqrt{1-xsu}\,\sqrt{1-ys(1-u)}} .
\]
\item[\textup{(b)}] The integral in \textup{(a)} is holomorphic on $(\mathbb C\setminus[1,\infty))^2$. It continues $F$ to this domain and may be differentiated under the integral sign.
\item[\textup{(c)}] For real $x,y<1$ and $\lambda=1-(1-xs)(1-ys)$,
\[
 F(x,y)=\frac1\pi\int_0^1\omega(s)\,\varphi(\lambda)\,\dd s ,
\]
where $\varphi$ is continued to $\mathbb C\setminus[1,\infty)$.
\item[\textup{(d)}] For real $A,B<1$ let $\Delta=\{p,q>0,\ p+q<1\}$, $f=1-Ap$, $g=1-Bq$. Then
\[
 F(A,B)=\frac{1}{\pi^2}\int_\Delta K\,\dd p\,\dd q,\qquad
 K=[pq(p+q)(1-p-q)fg]^{-1/2}.
\]
\end{itemize}
\end{lemma}
\begin{proof}
(a) The measures $\omega(s)\,\dd s/\pi$ and $\omega(u)\,\dd u/\pi$ are probability measures on $[0,1]$ with moments $\mathbb E[s^n]=\mu_n$ and $\mathbb E[u^k(1-u)^j]=\mu_k\mu_j/\binom{k+j}k$, by the beta integral and $\Gamma(n+\frac12)=\sqrt\pi\,\mu_n\,n!$. Expand both factors by $(1-z)^{-1/2}=\sum_n\mu_nz^n$, uniformly for $|x|,|y|\le\rho<1$, and integrate termwise. This gives the series of $F$.

(b) If $x\notin[1,\infty)$ and $0\le c\le1$, then $1-xc\notin(-\infty,0]$. On a compact subset of the domain the two factors under the roots therefore stay in a compact subset of $\mathbb C\setminus(-\infty,0]$. The integrand is holomorphic in $(x,y)$ and, together with its derivatives in $(x,y)$, bounded by a constant multiple of the integrable function $\omega(s)\omega(u)$. Holomorphy and differentiation under the integral sign follow, and the integral agrees with $F$ on the bidisc by (a).

(c) Fix $s$ and put $u=\sin^2\theta$, $v=\tan\theta$ in the inner integral of (a). It becomes
\[
 \frac2\pi\int_0^\infty
 \frac{\dd v}{\sqrt{(1+(1-xs)v^2)(1-ys+v^2)}}.
\]
Putting $v=\sqrt{1-ys}\tan\phi$ gives $\frac2\pi\int_0^{\pi/2}(1-\lambda\sin^2\phi)^{-1/2}\,\dd\phi$, where $1-\lambda=(1-xs)(1-ys)>0$. This integral is the continuation of $\varphi$ to $\lambda<1$.

(d) Substitute $p=su$, $q=s(1-u)$ in (a). Then $\dd p\,\dd q=s\,\dd s\,\dd u$, $s(1-s)=(p+q)(1-p-q)$ and $u(1-u)=pq/(p+q)^2$, so $\omega(s)\,\omega(u)\,\dd s\,\dd u=[pq(p+q)(1-p-q)]^{-1/2}\,\dd p\,\dd q$, while the two factors under the roots become $f$ and $g$.
\end{proof}

\subt{Classical series.}
Three evaluations serve as normalizations. With $\theta=z\partial_z$,
\[
 [(1+6\theta)f](1/4)=\frac4\pi,\qquad
 \sum_{n\ge0}(4n+1)(-1)^n\mu_n^3=\frac2\pi .
\]
The first is due to Ramanujan \cite{Ram14} and the second to Bauer \cite{Bau}; both are recorded on the first page of \cite{Zud09}. Bauer's series converges conditionally. By Abel's theorem its sum is the limit of $[(1+4\theta)f](z)$ as $z\to-1$ along the real axis, and by Lemma~\ref{lem:F}(b) this limit is the value at $z=-1$ of the holomorphic function $(1+4\theta)F(0,z)$. The third normalization is the series \eqref{eq:sigthree}; a short verification is included in \S\ref{s17}.

\section{A parameter curve for the first kernel}\label{s17}
Theorem~\ref{tU} is proved in four steps: analyticity of the grouped series, two operators, restriction to the curve, and normalization. Recall $a_{nk}$ and $\mathcal U[L]$ from \S\ref{sI}, write $\mathcal U=\mathcal U[1]$ and
\[
 F_n(x)=\sum_{k=0}^n\frac{(n+2k)!}{k!^3(n-k)!}\,x^{n-k},\qquad\text{so that}\qquad \mathcal U=\sum_{n\ge0}\binom{2n}nF_n(x)\,t^n .
\]
For related satellite identities see Cooper, Wan and Zudilin \cite[Lemma 2.2]{CWZ}. Their weighting by $w^{n+k}$ corresponds to $t=w^2,\ x=1/w$. The curve of Theorem~\ref{tU} is a different rational curve.

\subt{Analyticity.}
Removing $\binom{2n}n$ gives the ordinary generating function
\[
 \sum_{n\ge0} F_n(x)v^n=\frac{1}{1-xv}
 {}_2F_1\left(\tfrac13,\tfrac23;1;\frac{27v}{(1-xv)^3}\right)
\]
by summing first with $n-k$ variable. Put $v=4t\zeta$ and $h=4tx$. We have
\[
 (1-h)^3-108t=\frac{2(1-r)^3(9r-2)^2}{(2-r)^3}.
\]
If $h\ge0$, then $h<1$ and the argument of the Gauss function has modulus less than one for $|\zeta|\le1$. If $h<0$, write $d=-h=r(2-3r)/(2-r)<1/2$. The imaginary part of $\zeta/(1+d\zeta)^3$ has the sign of $\Imn\zeta$, since its numerator contains the positive factor
$1-3d^2|\zeta|^2-2d^3|\zeta|^2\Re\zeta$. On $[-1,1]$ the positive maximum occurs at 1. Thus the image under the hypergeometric argument avoids $[1,\infty)$ in both cases. Compactness gives a slightly larger disc, locally uniform in the parameters. Cauchy's estimates and $\binom{2n}n\le4^n$ justify the grouped series and the partial derivatives below.

\subt{Two operators.}
Let $\theta=t\partial_t$, $\delta=x\partial_x$. Write $D=6t(x+4)(1-10xt)$ and
\begin{align*}
 A_0&=192t^3x^4+16t^2x^3-20tx^2-60tx+x+6,\\
 A_1&=704t^3x^4-90tx^2-228tx+7x+39,\\
 A_2&=256t^3x^4-48t^2x^3-24tx^2+5x+27,\\
 P(z)&=2tA_0+2tA_1z+6tA_2z^2-(1+8xt)((1-4xt)^3-108t)z^3.
\end{align*}
Then $D\delta\mathcal U=P(\theta)\mathcal U$ and $\sum_{j=0}^4t^jP_j(\theta)\mathcal U=0$, with coefficients written on the left and
\begin{align*}
 P_0(z)&=-z^3(z-1),\\
 P_1(z)&=2z\big((11x+54)z^3+(81-x)z^2+(7x+39)z+x+6\big),\\
 P_2(z)&=-12x(2z+1)\big((7x+45)z^3+7xz^2+(6x-5)z+2x\big),\\
 P_3(z)&=8x^3(2z+1)(2z+3)(17z^2+24z+12),\\
 P_4(z)&=-80x^4(z+1)(2z+1)(2z+3)(2z+5).
\end{align*}
For verification, let $[b]_i$ denote a falling factorial. A factor $t^jx^d$ uses the source $(n-j,k-j+d)$ with coefficient ratio
\[
 \frac{[n]_j^2[k]_{j-d}^3[n-k]_d}
 {[2n]_{2j}[n+2k]_{3j-2d}} .
\]
In every term $0\le d\le j\le4$ and $3j-2d\le4$. Hence for $n\ge4$ no denominator vanishes and a term outside the support has zero numerator. In each operator replace $\theta,\delta$ by $n-j,n-k-d$ in that term. Multiplication by the ratio and addition give zero in $\Q(n,k)$. The four initial rows vanish as polynomials in $x$ by substitution. The scripts \texttt{Cartier/check\_recurrence.py} and \texttt{U\_operator.py} perform these finite expansions.

\subt{Restriction to the curve.}
Put $f=(\mathcal U,\theta\mathcal U,\theta^2\mathcal U,\theta^3\mathcal U)^t$ and let $M$ be the companion matrix $\theta f=Mf$ from the $P_j$. Thus the first three rows shift to the next coordinate, and the last row is minus the vector of the lower four coefficients divided by the leading coefficient. The rows of $N$ for $\delta f=Nf$ start with the ascending coefficients of $P/D$ and satisfy $N_{i+1}=\theta N_i+N_iM$. Differentiate before restricting to the curve. For $c=(2-r)(2r-1)$ take $w$ to be the ascending coefficient row in $z$ of
\[
 r(1-r)+\big((r+2)(1-r)+c\big)z-cP(z)/D .
\]
Then $Y=\mathcal U[L]=wf$, since $k=n-(n-k)$. Direct substitution in $\Q(r)$ gives
\[
 w'+w\left(\frac{t'}t M+\frac{x'}x N\right)
 =\left(-\frac1{2-r}+\frac1{2(1-r)}\right)w .
\]
The calculation in \texttt{U\_operator.py} uses Taylor coefficients under $t\mapsto t(1+\varepsilon)$ to keep the $t$-derivatives of $M$. Therefore $\sqrt{1-r}\,Y/(2-r)$ is constant on each of the two indicated intervals. On the curve the leading coefficient of the fourth-order equation equals $-(r-1)^3(9r-2)^2(15r^2-8r-4)/(r-2)^4$ and $D=3r(2r-1)^2(15r^2-8r-4)/(4(r-2))$. The rational calculation is therefore valid on $(0,1)$ outside $r=2/9$, $r=1/2$ and $r=(4+2\sqrt{19})/15$, and analyticity of $Y$ removes the last two points, which lie in the second interval. At $r\to0$ we have $t\to0$, $x\to-2$, and the constant is zero. At $r=2/3$ only $k=n$ survives and $L=2(6n+1)/9$. The required normalization is
\begin{equation}
 \sum_{n\ge0}(6n+1)\frac{(2n)!(3n)!}{216^n(n!)^5}
 =\frac{3\sqrt3}{\pi}. \label{eq:sigthree}
\end{equation}

\subt{Verification of the classical normalization.}
Here is a short check to fix the multiplier in \eqref{eq:sigthree}. Let $H(x)={}_2F_1(1/3,2/3;1;x)$. Clausen's identity and the quadratic transformation, or substitution in the differential equation at zero, give
\[
 H(x)^2=\sum_{n\ge0}\frac{(2n)!(3n)!}{(n!)^5}\left(\frac{z}{108}\right)^n,
 \qquad z=4x(1-x),\quad 0\le x<1/2 .
\]
For $0<u\le1/2$ put
\[
 x,y=\frac u2\big(3-3u+2u^2\mp(1-u)\sqrt{4u^2-4u+9}\big),\qquad
 m^2=\frac{2y'x(1-x)}{x'y(1-y)} .
\]
Both coordinates increase from zero and stay below one. Indeed, writing $v=u(1-u)$, the sum of their derivatives is $3(1-2v)$ and their product is $18v/(9-4v)$. Choose $m>0$. Then $H(y)=mH(x)$. To see this, for $a=x,y$ write
\[
 P_a=\frac{(1-2a)a'}{a(1-a)}-\frac{a''}{a'},\qquad Q_a=-\frac{2(a')^2}{9a(1-a)} .
\]
The pullback $H(a)$ satisfies $h''+P_ah'+Q_ah=0$. With $\ell=m'/m$ one gets
$P_y+2\ell=P_x$ and $Q_y+P_y\ell+\ell'+\ell^2=Q_x$ by substitution. At zero $x\sim u^2/3$, $y\sim3u$, $m\to1$, and the $y$ equation has a unique analytic solution with value one. At $u=1/2$ we have $y=1-x$, $z=1/2$, $y'/x'=1$, $m=\sqrt2$, and $m'/x'=4/3$. The algebra is checked in \texttt{anchor.py} by rationalizing the square root.

The Gauss equation and the logarithmic coefficient of $H(1-x)$ at zero give
\[
 H'(x)H(1-x)+H(x)H'(1-x)=\frac{\sqrt3}{2\pi x(1-x)}.
\]
Indeed the coefficient of $-\log x$ is $1/(\Gamma(1/3)\Gamma(2/3))$. Differentiating the multiplier relation and evaluating at $u=1/2$ gives $(4/3)H^2+2\sqrt2 HH'=4\sqrt3/\pi$. Multiplication by $3/4$ gives $(1+6z\partial_z)H^2=3\sqrt3/\pi$ at $z=1/2$, as claimed. This proves Theorem~\ref{tU}. \hfill$\square$

\subt{A cubic weight.}
The row $w$ expresses $\mathcal U[L]$ through the functions $\theta^i\mathcal U$, that is, as a sum with a cubic weight in $n$ alone. At $r=5/6$, where $36L=17n+28k+5$, the row $8820w$ gives
\[
 \sum_{n\ge0}\left(\frac{5}{6048}\right)^n
 F_n(108)\binom{2n}n
 (34848n^3-179460n^2+18475n+11835)=\frac{5145\sqrt6}{\pi}.
\]
The two weights agree after summation by the transverse differential identity.

\section{Two curves for the second kernel}\label{s18}
The proof of Theorem~\ref{tV} rests on a divergence identity on a simplex. With $b_{nk}$ and $I_{A,B}[L]$ as in \S\ref{sI} and $F$ as in \S\ref{s14} we have $I_{A,B}[1]=F(A,B)$. The subscripts are omitted when the curve is fixed.

\subt{A finite divergence calculation.}
Recall from Lemma~\ref{lem:F}(d) the simplex $\Delta$, the factors $f=1-Ap$, $g=1-Bq$ and the integrand $K$, for which $F(A,B)=\pi^{-2}\int_\Delta K\,\dd p\,\dd q$.
For $L=L_0+L_n n+L_k k$, the integrand for $I[L]$ is $K R_0/(fg)$, where
\[
 R_0=L_0fg+\tfrac12L_n(Apg+Bqf)+\tfrac12L_k Apg .
\]
Write $Y=I[L]$ and let $\rho=1/(2r)$ on the first curve and $\rho=0$ on the second. With primes denoting $r$-derivatives, $Y'-\rho Y$ has integrand $K P/(fg)^3$, where
\[
 P=fg\big(fg R_0'-\tfrac32 R_0(fg)'-\rho R_0fg\big).
\]
One checks that this equals, including the factor $K/(fg)^3$,
\begin{equation}
 \operatorname{div}\left(\frac{K}{(fg)^2}
 \left[pq(1,-1)H_1+(1-p-q)(p,q)H_2\right]\right).
 \label{eq:div}
\end{equation}
Here is a reproducible polynomial specification of $H_1,H_2$. For each of the two vector fields insert every monomial of total degree at most three in $p,q$. Multiply each resulting divergence by $(fg)^3/K$, append $-P$ to the twenty columns, and take coefficients of monomials in $p,q$. For both $26$ by $21$ matrices over $\Q(r)$ a null vector has last entry one. The script \texttt{V\_cubic.py} obtains it by elimination and verifies the polynomial identity after substitution. Any such vector gives the required pair from its first twenty entries.

The flux through the three sides vanishes in the limit. On $p=\epsilon$, the normal component has a factor $\epsilon$ and its integral is bounded by a constant times
\[
 \sqrt\epsilon\int_\epsilon^{1-2\epsilon}
 \frac{\dd q}{\sqrt{q(q+\epsilon)(1-q-\epsilon)}}
 =O\big(\sqrt\epsilon(1+|\log\epsilon|)\big).
\]
The bound at $q=\epsilon$ is identical. On $p+q=1-\epsilon$ the first vector is tangent and the second has a factor $\epsilon$, giving $O(\sqrt\epsilon)$ after integration. The bounds hold uniformly locally in $r$ away from poles of the rational coefficients, and the original integrals extend across such exceptional parameters. For the pairs produced by \texttt{review/check\_parametric.py} the coefficients have no pole in the open parameter interval. This proves $Y'=\rho Y$.

At $r=1/4$ in \eqref{eq:vfirst} the surviving terms give a quarter of $(1+6\theta)f(1/4)$ in the notation of \S\ref{s16}. For \eqref{eq:vsecond} let $J(B)=F(0,B)=\sum_{n\ge0}\mu_n^3 B^n$. By Lemma~\ref{lem:F}(b) the function $F$ is holomorphic at $(0,-1)$, so $A\partial_A F=O(r^2)$ as $r\to0$, while the coefficient of $k$ in the weight is $O(1/r)$ and that of $n$ tends to $8$. The limit of the weighted sum is therefore $2J(-1)-8J'(-1)=4/\pi$ by Bauer's series, interpreted by Abel's theorem as in \S\ref{s14}. This proves Theorem~\ref{tV}.\hfill$\square$

\subt{Eliminating the inner moment.}
A weight in $n$ alone can be reached at the cost of degree three. For a polynomial weight in $n$ use its falling factorial expansion. The moment of $[n]_j$ is the $j$th derivative of $F(\lambda A,\lambda B)$ at $\lambda=1$, so its integrand is $K/(fg)^j$ times
\[
 \sum_{i=0}^j\binom ji\left(\tfrac12\right)_i\left(\tfrac12\right)_{j-i}(Apg)^i(Bqf)^{j-i},
\]
where $(a)_i$ denotes the rising factorial. On the first curve put
\begin{align*}
 \mathcal C_1(n)&=32r(r-1)(2r-1)^2(8r^2-5r+1)\,n^3\\
 &\quad+12(256r^6-528r^5+472r^4-252r^3+81r^2-14r+1)\,n^2\\
 &\quad+2(4r-1)(352r^5-560r^4+388r^3-138r^2+29r-3)\,n\\
 &\quad+(4r-1)(192r^5-288r^4+192r^3-62r^2+11r-1),
\end{align*}
and on the second curve, with $s=r(1-r)$,
\begin{align*}
 \mathcal C_2(n)&=8(s-1)^2(s^2-2s+2)(2s^2-2s+1)\,n^3\\
 &\quad+12(4s^6-14s^5+23s^4-22s^3+15s^2-6s+1)\,n^2\\
 &\quad+2(s-1)(22s^5-42s^4+53s^3-29s^2+11s-3)\,n\\
 &\quad+(s-1)(2s-1)(6s^4-7s^3+9s^2-s+1).
\end{align*}
Then, on the parameter intervals of Theorem~\ref{tV},
\[
 I_{1-4r,r}[\mathcal C_1]=(5r-1)(4r^2+2r-1)\,\frac{2\sqrt r}{\pi},\qquad
 I_{-r^2,-(1-r)^2}[\mathcal C_2]=s(1-2s-s^2)\,\frac4\pi .
\]
Indeed, let $L$ be the linear weight of Theorem~\ref{tV} on the curve in question and $d$ the polynomial factor on the right. The integrand of $I[\mathcal C_i]-d\,I[L]$ is $K/(fg)^3$ times a polynomial, and it is a divergence of the form \eqref{eq:div} with $H_1,H_2$ of total degree three, found by the same elimination. The flux estimate is unchanged, and no division by $d$ occurs. Both identities are verified in \texttt{V\_cubic.py}. For example, on the second curve at $r=1/3$ write
$c_{nk}=b_{nk}4^{n-k}/(-576)^n$. The weights $9L$ and $3^{12}\,\mathcal C_2$ give
\begin{align*}
 \sum_{n,k} c_{nk}(65n+15k+16)&=36/\pi,\\
 \sum_{n,k}c_{nk}(2700880n^3+1370892n^2+1237166n+266385)&=239112/\pi .
\end{align*}

\section{Two Pell specializations}\label{s19}
The two substitutions below give rational coefficients in identities for rational multiples of $1/\pi$. They are consequences of Theorems~\ref{tU} and~\ref{tV}.

\subt{First kernel.}
Let $m\ge3$ be an integer and set
\[
 r=\frac{m}{m+1},\quad h=4xt=\frac{m(m-2)}{(m+1)(m+2)},\quad
 \tau=\frac{t}{(1-h)^3}=\frac{m(m+2)^2}{4(5m+2)^3}.
\]
Define $P_k(h)={}_2F_1(-2k,\tfrac12;k+1;h)$,
$C_k=(2k)!(3k)!/(k!)^5$ and $\Theta_h=h\partial_h$. Then
\begin{align}
 &\sum_{k\ge0}C_k\tau^k
 \left[\left(\frac{3m^2(m+2)}{2(5m+2)}
 +\frac{2m(m+1)(7m-2)}{5m+2}k\right)P_k(h)
 +(3m+2)\Theta_hP_k(h)\right]\notag\\
 &\hspace{35mm}=\frac{(m+1)\sqrt{(m+2)(5m+2)}}{2\pi}. \label{eq:pellU}
\end{align}
Indeed $x>0$ here, so absolute convergence allows summation first at fixed $k$. With $n=k+j$ the inner series is
\[
 {}_2F_1(k+\tfrac12,3k+1;k+1;h)=(1-h)^{-3k-1/2}P_k(h)
\]
by Euler's transformation. After multiplication by $(m+1)^2$, the original weight acts on that inner series as $m+(3m+2)(k+\Theta_h)+(m+2)(m-1)k$. Applying it before substitution and removing the factor $(1-h)^{-1/2}$ gives \eqref{eq:pellU}. The square condition for the radical is $(5m+6)^2-5v^2=16$. The branch $m_0=0$, $m_1=6$, $m_{i+1}=7m_i-m_{i-1}+6$ starts $0,6,48,336$. Indeed $5m_i+6+v_i\sqrt5=(6+2\sqrt5)((7+3\sqrt5)/2)^i$, and the two integer sequences follow the same second-order recurrence before the shift.

\subt{Second kernel.}
Expand $\varphi(\lambda)$ in Lemma~\ref{lem:F}(c), where $\lambda=(A+B)s-ABs^2$, and integrate termwise; this is legitimate when $|A+B|+|AB|<1$. With $N\ge0$ and $0\le j\le N$ the result is
\[
 F(A,B)=\sum_{N,j} B_{N+j} B_N^2\binom Nj
 \left(\frac{A+B}{64}\right)^{N-j}
 \left(\frac{-AB}{256}\right)^j .
\]
The old outer degree is $n=N+j$. Here $N$ counts the degree in the Gauss series and $j$ selects its quadratic terms. This is a form of the generating function in \cite[(7.1)]{CWZ}. On the first curve of Theorem~\ref{tV}, for $1/4\le r\le1/3$ the two bases are nonnegative and $|A+B|+|AB|<1$. Termwise differentiation is valid in a neighbourhood. The weight acts on the two monomials by logarithmic derivatives $6r$ and $2+2r$, respectively, so the resulting weight is $r(6N+1)+2(1-2r)j$. At a zero of a base this statement is understood by continuity.
For any positive solution $q^2-3m^2=1$, choose $r=m^2/q^2$. Multiplication by $q^2$ yields
\[
 \sum_{N,j} B_{N+j} B_N^2\binom Nj
 \frac{[m^2(m^2-1)]^j}{(64q^2)^{N-j}(256q^4)^j}
 \big[m^2(6N+1)+2(m^2+1)j\big]=\frac{2mq}{\pi}.
\]
For $(q,m)=(7,4)$ we can divide the weight by two, giving $48N+17j+8$ and $28/\pi$.

\section{A bilinear identity for \texorpdfstring{$1/\pi^2$}{1/pi squared}}\label{s20}
The proof of Theorem~\ref{tbil} has two parts: the left side of \eqref{eq:quad} is constant, and its value is found at the boundary point $s=0$. Recall $W(s)=F(-r^2,-(1-r)^2)$ with $s=r(1-r)$, and the polynomials $D=(2s-1)(4s-1)(s^2-2s+2)$ and $E=6s^2-8s+3$. The symmetry of $F$ makes $W$ single valued on $0<s<1/4$. Derivatives of $W$ are taken with respect to $s$.

\subt{Proof of constancy.}
Set $P=D'/(2D)$ and $Q=E/(4D)$. A differential certificate gives
\begin{equation}
 W'''+3PW''+(P'+2P^2+4Q)W'+(2Q'+4PQ)W=0 .
 \label{eq:Wpf}
\end{equation}
We specify the check so that the certificate can be reconstructed without recognizing a differential equation from truncated series. Write $\vartheta=r\,\dd/\dd r$,
$D_0=(r^2+1)(r^2-2r+2)(2r^2-2r+1)$ and
\begin{align*}
 c_0&=2r^3(2r-1)(3r^2-3r+2)/D_0,\\
 c_1&=(22r^6-39r^5+36r^4-14r^3+3r^2-3r+4)/D_0,\\
 c_2&=3(4r^6-9r^5+11r^4-6r^3+3r-2)/D_0,\qquad c_3=1 .
\end{align*}
For the integrand $K$ of Lemma~\ref{lem:F}(d) put $T_j=(fg)^j\vartheta^j K/K$. Starting from $T_0=1$, use
\[
 T_{j+1}=fg\,\vartheta T_j-(j+\tfrac12)T_j\vartheta(fg).
\]
For the two polynomials $H_1,H_2$ of total degree three in $p,q$ stored in \texttt{V\_Sh/previous/pf.txt}, the divergence \eqref{eq:div}, with the same prefactor $K/(fg)^2$, is
$-K\sum_{j=0}^3 c_jT_j/(fg)^j$. Both sides are $K/(fg)^3$ times a polynomial, and the polynomial identity obtained after clearing denominators is checked in \texttt{V\_Sh/previous/verify.py}. The coefficients of $H_1,H_2$ are rational functions of $r$ whose only real pole is $r=1$, so the same flux estimate applies on $0<r<1$. Hence $\sum c_j\vartheta^j W=0$. Substituting $\vartheta=r(1-2r)\partial_s$ gives \eqref{eq:Wpf}. Differentiating the left side of \eqref{eq:quad} now gives $2DW$ times the left side of \eqref{eq:Wpf}. In particular no nonvanishing hypothesis on $W$ is needed.

\subt{Boundary value.}
Let $J(B)$ be as in \S\ref{s18} and $\theta=B\partial_B$. We need the derivative in the first variable at $(0,-1)$. For $|B|<1$,
\begin{equation}
 \partial_A F(0,B)+(\tfrac12+4\theta+8\theta^2)J(B)
 =(1+B^{-1})(4\theta^2+\theta)J(B). \label{eq:shiftA}
\end{equation}
In fact, division of the coefficient of $B^n$ by $\mu_n^3$ reduces this to
\[
 \frac{n+1/2}{4(n+1)^2}+\frac12+4n+8n^2
 =d_n+\left(\frac{n+1/2}{n+1}\right)^3d_{n+1},
 \qquad d_n=n(4n+1).
\]
By Lemma~\ref{lem:F}(b) the functions $J(B)=F(0,B)$ and $\partial_AF(0,B)$ are holomorphic on $\mathbb C\setminus[1,\infty)$. Hence \eqref{eq:shiftA} persists on this domain away from $B=0$, by the identity theorem. At $B=-1$ the factor $1+B^{-1}$ vanishes and $(4\theta^2+\theta)J$ is holomorphic, so the right side of \eqref{eq:shiftA} vanishes there. In the rest of this paragraph $J,J_1,J_2$ denote the value and the first two ordinary derivatives of $J$ at $-1$. We obtain
\[
 \partial_A F(0,-1)=-J/2+12J_1-8J_2.
\]
Use the branch $r=s+s^2+O(s^3)$ as $s\to0$; by Lemma~\ref{lem:F}(b) the function $W$ extends analytically to a neighbourhood of $s=0$. Since $A=-r^2=-s^2+O(s^3)$ and $B=-(1-r)^2=-1+2s+s^2+O(s^3)$, the chain rule and the last identity give
\[
 W(0)=J,\quad W'(0)=2J_1,\quad
 W''(0)=-2\partial_A F(0,-1)+2J_1+4J_2=J-22J_1+20J_2.
\]
Bauer's identity gives $J_1=(J-2/\pi)/4$. By Clausen's identity,
$J(B)={}_2F_1(1/4,1/4;1;B)^2$. The Gauss equation yields
$J_2=J_1^2/(2J)+5J_1/4-J/16$, where $J>0$ by the integral. Inserting $D(0)=2$, $D'(0)=-14$, $E(0)=3$ into the left side of \eqref{eq:quad} at $s=0$ gives $7J^2-116JJ_1+80JJ_2-8J_1^2$, and the last two relations turn this into $2(J-4J_1)^2=8/\pi^2$. The shift and this simplification are checked in \texttt{anchor.py}. Finally $r=1/3$ gives $s=2/9$ and
$(W,W',W'')=(C_0,9C_1,81C_2/2)$ by direct differentiation. Multiplying \eqref{eq:quad} by 81 gives the asserted binomial identity. \hfill$\square$

\subt{Relation to a known equation.}
The projective equation underlying \eqref{eq:Wpf} is related to the Schwarzian equation of the Shimura curve of discriminant ten, computed by Elkies \cite{Elk98} and recorded by Tu \cite[Section~5.1]{Tu14}. Explicitly, let $T=4(1-s)^3/s^2$ and let $\{T,s\}$ denote the Schwarzian derivative. Then
\[
 Q-\tfrac12P'-\tfrac14P^2
 =\frac{3T^4-119T^3+3157T^2-7296T+10368}
 {16T^2(T-2)^2(T-27)^2}(T')^2+\tfrac12\{T,s\}.
\]
This rational identity is checked in \texttt{V\_Sh/verify.py}. The first-integral proof uses only the explicit differential certificate and the boundary value.

\section{Code and reproducibility}\label{scode}
The finite computations are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{00\_Double\_sums\_Parts\_I\_II}; it is the package described in \cite{PartI}. The directory \texttt{anc} holds the programs referred to in the text. After installing the packages listed in \texttt{requirements.txt}, the command \texttt{python run.py}, run with assertions enabled, executes all of them and requires no external data. The directory \texttt{review} holds a second implementation of the computations behind Theorems~\ref{tU}--\ref{tbil}. It shares no code with the programs in \texttt{anc}; its check of the certificate for \eqref{eq:Wpf} reads the data file \texttt{pf.txt}.

\subt{What is checked.}
All identities between polynomials and rational functions are verified in exact arithmetic. A successful run does not replace the analytic arguments: convergence, analytic continuation, the flux estimates and the classical series are addressed in the text.
\begin{center}\small
\begin{tabular}{@{}l p{98mm}@{}}\toprule
File & Mathematical role\\\midrule
\texttt{Cartier/check\_recurrence.py} & Verifies the fourth-order recurrence behind the operators $P_j$ of \S\ref{s17} on coefficients, including the boundary rows.\\[3pt]
\texttt{U\_operator.py} & Verifies the operator $P(\theta)$ for $x\partial_x$, the first-order equation on the curve of Theorem~\ref{tU} and the cubic weight at $r=5/6$.\\[3pt]
\texttt{anchor.py} & Checks the normalization \eqref{eq:sigthree}, the shift identity \eqref{eq:shiftA} with the boundary values of \S\ref{s20}, and the indexing of the second Pell family.\\[3pt]
\texttt{V\_cubic.py} & Constructs the polynomials $H_1,H_2$ of \eqref{eq:div} for both curves of Theorem~\ref{tV} by elimination and verifies the divergence identities, including the cubic weights.\\[3pt]
\texttt{transformations.py} & Checks the expansion and the substitutions of \S\ref{s19}.\\[3pt]
\texttt{V\_Sh/previous/verify.py} & Verifies the certificate \texttt{pf.txt} for the third-order equation \eqref{eq:Wpf} and its symmetric-square structure.\\[3pt]
\texttt{V\_Sh/verify.py} & Verifies the rational pullback to the discriminant-ten equation and the specialization at $r=1/3$.\\[3pt]
\texttt{sample.py} & Additional diagnostic. Finite sums for the identities of \S\S\ref{s17}--\ref{s20}. These checks do not prove equality.\\\bottomrule
\end{tabular}
\end{center}

\subt{The second implementation.}
The program \texttt{review/check\_parametric.py} redoes \S\S\ref{s17}--\ref{s19}: the two operator identities of \S\ref{s17} on coefficients, generically and on all rows with $n\le16$; the first-order equation on the curve of Theorem~\ref{tU}, by a computation with truncated series over $\Q(r)$, with the list of exceptional parameters; the normalizations at $r=2/3$ and $r=5/6$; the two identities behind the multiplier relation $H(y)=mH(x)$; the divergence certificates for both curves of Theorem~\ref{tV} and for the two cubic weights, constructed anew by linear algebra over $\Q(r)$; and the expansion and substitutions of \S\ref{s19}. The program \texttt{review/check\_bilinear.py} redoes \S\ref{s20}: the divergence certificate with the prefactor $K/(fg)^2$, the passage from the operator in $r$ to \eqref{eq:Wpf}, the derivative of the left side of \eqref{eq:quad}, the coefficient identity behind \eqref{eq:shiftA}, the boundary values, the constant $2(J-4J_1)^2$ and the specialization at $r=1/3$. It also confirms that the certificate fails if the prefactor is replaced by $K/(fg)^3$. The program \texttt{review/check\_formulas.py} evaluates Theorems~\ref{tU} and~\ref{tV}, the two Pell families and the cubic weights numerically at parameters other than those used in \texttt{sample.py}; it is a diagnostic and proves nothing.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. obtained the results, wrote the original manuscript and the programs of the directory \texttt{anc}. S.P.M. carried out an independent audit of the arguments, which led to the corrections and additions of the present version and to the second implementation in the directory \texttt{review}.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The finite computations were verified in exact arithmetic by the programs of the directory \texttt{anc}, and again by the programs of the directory \texttt{review}, which were written during the audit and share no code with the former. The authors are responsible for the content.

\end{document}